\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}

\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}

\newcommand{\Fl}{\FF_\ell}

\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}

\newcommand{\Gal}{\mathrm{Gal}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\rk}{\mathrm{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\CH}{\mathrm{CH}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\DeclareMathOperator{\sgn}{sgn}
\begin{document}
\title[Rational points and the orientation of a K3 pencil]{Rational points on a genus-two curve and the unique exceptional parameter in a K3 pencil}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}
\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Rational points on a genus-two curve and the unique exceptional parameter in a K3 pencil}}
\date{1 January 2027}
\begin{abstract}
We determine all rational points of the genus-two curve
$y^2=-3(t^2-3)(t^2+5)(t^2-3t+6)$. They are $(1,\pm12)$.
A Richelot correspondence gives a rank bound by odd-degree
two-descent. An auxiliary elliptic curve compares reductions at
7 and 11 and places every rational point over a single residue of
the parameter. We prove uniqueness there by a first-order
calculation on the original Jacobian. For a K3 pencil with two
prescribed reductions, the only rational parameter at which the
orientation can occur among the finite characters of mixed powers
with the smooth four-root cover underlying a reciprocal double octic
is one. At this parameter we exhibit 800 copies of a volume-ideal
quotient as a direct summand of a cycle-map cokernel at every odd
prime. Full connected symplectic monodromy on the rank-ten factor
suffices to identify the entire cokernel.
\end{abstract}
\maketitle
\tableofcontents
\section{Two rational-point problems}
The six roots of a product of three irreducible quadratics can
produce an even-degree model on which neither rational point at
infinity nor a rational Weierstrass point is available for descent.
Here it is useful to compute the rank on an isogenous Jacobian and
to work locally on the original curve. A further arithmetic step
brings all rational points into the two residue disks where the
differential gives uniqueness.

\begin{maintheorem}[Rational points]\label{A}
Let $\mathcal C$ be the smooth projective model of
\begin{equation}\label{aff}
 y^2=-3(t^2-3)(t^2+5)(t^2-3t+6).
\end{equation}
Then
\[
 \boxed{\mathcal C(\QQ)=\{(1,12),(1,-12)\}},\qquad
 \rk\operatorname{Jac}(\mathcal C)(\QQ)=1 .
\]
\end{maintheorem}

The application concerns the minimal resolution $S_t$ of the
double cover of $\PP^1\times\PP^1$ given on the affine chart by
\[
 w^2=x(x-3)(y-1)(y-3)(x^2+t^2+y^2-xty-4).
\]
Write $t=u/v$ in lowest terms, $v>0$. Only for this application impose
\begin{equation}\label{cong}
           (v,143)=1,\qquad u\equiv v\pmod {143}.
\end{equation}
We write $\QQ_p$ for the $p$-adic field, $\ZZ_p$ for its integer
ring and $\FF_q$ for a finite field of order $q$. We normalise
$v_p(p)=1$, with $v_p(0)=+\infty$. A nonzero rational $a$ gives
the quadratic character $\chi_a(g)=g(\sqrt a)/\sqrt a$ of
$\Gal(\Qbar/\QQ)$, possibly trivial. Write $[a]$ for a rational square class, represented when convenient
by its signed squarefree integer. Introduce the homogeneous forms
\[
 \begin{aligned}
 A&=u^2-3v^2,& B&=u^2+5v^2,\\
 C&=u^2-3uv+6v^2,& D_r&=(u-7v)(u-rv)\qquad(r=\pm2).
 \end{aligned}
\]
Put $L_t=t^2-4$. By \cite[Theorem~8.2]{XV} the determinant character of
the rank-seven anti-invariant cohomology with twist one is the
quadratic character of $\delta=[300ABCD_2]$. Indeed the four
values of the conic at the grid intersections are the four forms
divided by $v^2$, with $r=2$, and the constant product is
$(-4)5(-3)5=300$. The reductions in \eqref{cong} keep the surface
in the specified smooth family, as verified below. Here a node
character records the interchange of two conjugate intersections of
one grid line with the quadratic component. A pole character
records the interchange of the two points above infinity on a row
of the reciprocal cover. The four node characters have
classes $L_t$ times $-4,5,-3,5$. The four pole characters of the
reciprocal threefold with rows given in the section on mixed cycles have classes $2,-1,7,-14$.
These characters together generate
\[
       H_t=\langle[-1],[2],[3],[5],[7],[L_t]\rangle .
\]
Indeed the first node class and $[-1]$ give $[L_t]$, after which
the other node classes give $[3]$ and $[5]$.

\begin{maintheorem}[The orientation test]\label{B}
For every rational parameter satisfying \eqref{cong},
\[
                \delta\in H_t\quad\Longleftrightarrow\quad t=1.
\]
\end{maintheorem}

The classification has no height cutoff.
The two theorems above are independent of reciprocity for Galois
representations. In \cref{geom} the direct summand is independent
of the monodromy hypothesis on the rank-ten factor. We use that
hypothesis to control all complementary summands.

\subsection*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,e/.style={-{Stealth[length=4pt]},black!70},
 b/.style={draw=linkgreen,rounded corners=2pt,text width=37mm,align=center,minimum height=11mm}]
\node[b] (a) at (0,0) {Three square classes\\and an elliptic curve};
\node[b] (b) at (5,0) {Reduction at 7 and 11\\one parameter residue};
\node[b] (c) at (10,0) {All rational points\\\cref{A}};
\node[b] (d) at (0,-1.7) {Richelot isogeny\\and two-descent};
\node[b] (f) at (10,-1.7) {Orientation test\\\cref{B}};
\node[b] (g) at (5,-1.7) {Jacobian logarithm\\over $\QQ_{11}$};
\draw[e](a)--(b);\draw[e](b)--(c);\draw[e](d)--(g);\draw[e](g)--(c);\draw[e](c)--(f);
\end{tikzpicture}
\end{center}

\section{Forcing the parameter into one residue class}
Here the rational parameter has no congruence restriction. The two
points at infinity of \eqref{aff} are defined over $\QQ(\sqrt{-3})$
and are conjugate. No quadratic factor has a rational root. We may
therefore take a finite $t=u/v$ as above, with $ABC\ne0$.

\begin{lemma}\label{single}
Every rational point satisfies
$\big([A],[B],[C]\big)=(-2,6,1)$.
\end{lemma}
\begin{proof}
The product $-3ABC$ is a square and $B,C>0$. The three pairwise
absolute resultants are $64,54,46$ in the order $AB,AC,BC$.
A prime dividing a form cannot divide $v$. Away from 3, an odd
valuation must be shared with another form, so the prime divides
their resultant. Thus for $S=\{1,2,3,6\}$ and $T=S\cup23S$ the
possibilities $(a,b,c)$ lie in $(-S)\times T\times T$, with
$-3abc$ a square. There are 32 triples.
For $m=2^j$, enumerate the pairs
\[
       (i,1)\ (0\le i<m),\qquad (1,2i)\ (0\le i<m/2).
\]
Every primitive pair is represented up to unit scaling, which
changes each form by a square. Keep a triple if some such pair
makes $aA,bB,cC$ all squares modulo $m$, including zero. The
counts for $m=4,8,16,32$ are $10,8,2,1$. At 16 the survivors
are $(-2,46,69)$ and $(-2,6,1)$, and only the second survives
at 32. This complete finite test uses the set
$\{j^2\bmod m:0\le j<m\}$ and is reproduced by \file{global_check.py}.
\end{proof}

In particular there are $a,b\in\QQ$ with $t^2-3=-2a^2$ and
$t^2+5=6b^2$. Consider the elliptic curve and its two points
\[
 E_0:\quad y^2=x(x+9)(x-15),\qquad
 Q=(-3t^2,18tab),\qquad P_E=(-3,18).
\]
Indeed $(-3t^2)(9-3t^2)(-15-3t^2)=324t^2a^2b^2$ and $t=a=b=1$
gives the second point. We use the Mordell--Weil theorem and the usual full two-descent
map \cite[Theorem VIII.6.7 and Propositions VII.3.1(b) and X.1.4]{Sil}. Only the rank and reduction modulo
three in the group of rational points are needed.

\begin{lemma}\label{group}
One has $\rk E_0(\QQ)=1$ and $E_0(\QQ)/3E_0(\QQ)$ is cyclic of order
three, generated by $P_E$.
\end{lemma}
\begin{proof}
The orders of the reductions at $7,11,13$ are respectively $12,12,20$,
by summing the numbers of square roots of the cubic and adding one.
Reduction at primes different from the torsion prime is injective
on its primary part. For the primes $7,11,13$ the gcd of the two
other orders is respectively $4,4,12$, which excludes all three
primary parts. For any other prime use $\gcd(12,12,20)=4$.
This bounds the torsion by four, attained by
the three roots and infinity. Thus $P_E$ has infinite order.

For the upper bound on rank use the injection of $E_0(\QQ)/2E_0(\QQ)$
by the classes of $x,x+9,x-15$. At a root replace its zero coordinate
by the product of the other two, and use the trivial triple at infinity.
Outside $2,3,5$ all valuations are even, since a locally integral $x$ cannot
meet two distinct roots there, and a negative valuation must be even.
The second coordinate is positive in square classes, and the product
is a square. Start with these conditions on signed squarefree divisors
of 30. The following necessary local tests leave 20 triples at 2
and eight after the further test at 3.
\begin{enumerate}
\item At 2, for integral $x$ use its residues modulo $64$. Ignore
coordinates divisible by $16$. On each remaining coordinate require
that its product with the proposed square class be a local square.
The residue determines the valuation and the odd unit modulo 8.
For $v_2(x)=-2$ use the triples $(i,i+36,i-60)$ with
$i=1,3,5,7$. For $v_2(x)\le-4$ the three classes agree, hence
are trivial by their product.
\item At 3 use residues modulo 27, ignoring coordinates divisible
by 27. The remaining valuations and units modulo 3 are determined.
For negative valuation all three classes agree and are trivial.
\end{enumerate}
For either test one takes the union over its local possibilities.
The eight survivors are
\[
\begin{array}{rrrr}
(1,1,1)&(5,6,30)&(3,1,3)&(15,6,10)\\
(-1,6,-6)&(-5,1,-5)&(-3,6,-2)&(-15,1,-15).
\end{array}
\]
Thus the dimension modulo two is at most three. The rational
two-torsion accounts for two dimensions and $P_E$ supplies the
lower bound one for the rank. There is no rational three-torsion and the
image of $P_E$ has order six at 7. In a group of order twelve
such a point is not divisible by three. This proves the claim.
\end{proof}

\begin{proposition}\label{diskforced}
Every rational point of \eqref{aff} satisfies $t\equiv1\pmod{11}$.
\end{proposition}
\begin{proof}
The class $-2$ is a nonsquare at 7 and $6$ is a nonsquare at 11. In each case \cref{single} excludes $p\mid v$,
since $A$ and $B$ would then be nonzero squares modulo $p$.
Testing $-2(t^2-3),6(t^2+5),t^2-3t+6$ for squareness, including
zero, gives the following complete table. The abscissas are obtained
by the group law. In each row $3P_E$ has ordinate zero.
\[
\begin{array}{c|c|rrr}
p&t\bmod p&x(P_E)&x(2P_E)&x(3P_E)\\\hline
7&1&4&2&1\\
11&1,5&8&5&2
\end{array}
\]
Thus $P_E$ has order six in both reductions. The congruence at 7
implies $Q\equiv\pm P_E$ there. Consequently $Q$ is nonzero
modulo $3E_0(\QQ)$. By \cref{group} its class is $\pm P_E$ there,
so its reduction at 11 is nonzero modulo $3E_0(\FF_{11})$.
If $t\equiv5$ at 11, then $x(Q)=2$ in that reduction, giving
a point of order two and hence divisible by three. This contradiction
leaves only $t\equiv1$.
\end{proof}

\section{A rank bound for the common sextic}\label{both:section}
Set
\[
 f_1=t^2-3,\qquad f_2=t^2+5,\qquad f_3=t^2-3t+6.
\]
The three square classes $[-2],[6],[1]$ make $-3f_1f_2f_3$ a
square, since $(-3)(-2)6=36$. We first determine an upper bound on the rank, before imposing any parameter congruences.

\begin{lemma}\label{both:rank}
The Jacobian of the smooth projective model $\mathcal C$ of
\begin{equation}\label{both:sextic}
                 y^2=-3 f_1(t)f_2(t)f_3(t)
\end{equation}
has Mordell--Weil rank at most one over $\QQ$.
\end{lemma}

\subsection{A Richelot correspondence with its sign fixed}
We give an explicit correspondence, including the verification on
differentials. This avoids any convention on the quadratic twist of
the Richelot dual. Put
\[
 (h_1,h_2,h_3)=\tfrac{1}{24}
 (-3u^2+2u+15,\ 3u^2-18u+9,\ 16u),\qquad
 R(t,u)=f_1(t)h_1(u)+f_2(t)h_2(u).
\]
Here $u$ is an independent coordinate on the second line,
unrelated to the numerator of a rational parameter.
The polynomial $R$ is monic quadratic in $u$ and
\[
           R(t,u)+f_3(t)h_3(u)=(t-u)^2.
\]
On $\mathcal C$ take both roots $u$ of $R(t,u)=0$, and set
\[
               yV=3 f_1(t)h_1(u)(t-u).
\]
Since $f_1h_1=-f_2h_2$ and $(t-u)^2=f_3h_3$ on the
correspondence, one gets $V^2=3h_1h_2h_3$. With $X=-18u$,
$W=7776V$, this becomes the odd-degree model $C'$ given by
\begin{equation}\label{both:dual}
 W^2=F(X)=X(X^2+108X+972)(X^2+12X-1620).
\end{equation}
The smooth projective curves have genus two by the degrees and
separability of the two polynomials. The two roots used above are generically distinct,
since $R(1,u)=u^2-14u/3+1$ has discriminant $160/9$.

The degree-two divisor obtained on $C'$ minus twice its point at
infinity gives a rational map $\mathcal C\to J'=\operatorname{Jac}(C')$.
It extends to the whole smooth projective curve by properness.
The induced homomorphism of Jacobians pulls an invariant
differential back by summing its two pullbacks in the correspondence.
This follows from the Abel map and addition, or by working on an
open set where the two points can be ordered after an \'etale
base change. On either sheet differentiation of $R=0$ gives
\[
 \frac{du}{V}
 =\frac{16t f_3(t)}{R_u(t,u)(t-u)}\,\frac{dt}{y},
\]
using $f'_1 f_2-f_1 f'_2=16t$. For $j=0,1$, partial fractions
in the second variable give
\[
 \sum_{R(t,u)=0}\frac{u^j}{R_u(t,u)(t-u)}
            =\frac{t^j}{R(t,t)}.
\]
Since $R(t,t)=-16t f_3(t)/24$, the pullbacks of $u^jdu/V$
are $-24 t^jdt/y$. They form a basis. The homomorphism is therefore
an isogeny over $\QQ$. It suffices to bound the rank of $J'$.

\subsection{Global descent data}
We now work entirely on the odd-degree model.
\begin{proof}[Proof of \cref{both:rank}]
The discriminant of $F$ is $2^{38}3^{39}5^4 23$. Set
$\Sigma=\{2,3,5,23\}$ and
\[
 K=\QQ(s),\ s=\sqrt6,\qquad L=\QQ(h),\ h=\sqrt{46},\qquad
 \theta=-54-18s,\quad \psi=-6-6h.
\]
The \'etale algebra of $F$ is $\QQ\times K\times L$, using
$0,\theta,\psi$ for its three components.
By odd-degree two-descent
\cite[\S4, Lemmas 4.1, 4.3, 4.4, 4.8 and Proposition 4.6]{both:Stoll}
the group $J'(\QQ)/2J'(\QQ)$ injects into the kernel of the norm
on square classes of this algebra. The rational component is
determined by the other two, since the product of the three
component norms must be a square and the first norm is the identity. On a point away from the branch locus
minus infinity, the retained classes are $X-\theta,X-\psi$.
For a conjugate pair of points subtract twice infinity and take
the products of the two values in each component. The map commutes
with completion. The same descent gives even valuations outside
$\Sigma$ and $\dim_{\FF_2}J'(\QQ)[2]=3-1=2$.

The quadratic field discriminants are $24$ and $184$. The Minkowski
bounds $\sqrt{24}/2<3$ and $\sqrt{184}/2<7$ show that after
inverting $\Sigma$ both class groups are trivial. Indeed every
ideal class has a representative of norm at most six, supported
over $2,3,5$. Dividing out a square therefore allows one to take
$\Sigma$-unit representatives for every retained class.
In $K$ the primes $5,23$ split and $2,3$ ramify. In $L$ the
primes $3,5$ split and $2,23$ ramify. There are six primes over
$\Sigma$ in either field. By the unit theorem both square-class
spaces of $\Sigma$-units have dimension $6+2=8$.
In their direct sum use the following ordered lists, first $K$
followed by $L$.
\begin{align*}
 K\qquad &s,\ 2s,\ 5s,\ -1,\ s-1,\ 2s-1,\ 2s+1,\ s-2,\\
 L\qquad &h,\ 2h,\ 3h,\ 5h,\ -1,\ h-1,\ 7h-2,\ h-4 .
\end{align*}
Their norms are supported on $\Sigma$. Independence follows from
rank sixteen in the finite local test below, so these are bases.

At the embeddings $s,h>0$ the ordered roots of $F$ are
$\theta,\psi,\bar\theta,0,\bar\psi$, where bars denote quadratic
conjugation. For a real point away from the branch locus,
$X-\theta>0$ and $X-\psi$ has the same sign as $X-\bar\theta$,
by the intervals where $F$ is positive. These two conditions extend
by continuity and multiplication to the real local image since
the classes of real points minus infinity generate that image
\cite[Lemma 4.8]{both:Stoll}. In the indicated ordering of the
columns these conditions have hexadecimal masks $\mathtt{0008}$
and $\mathtt{10ff}$ with the first column at bit zero. Indeed only
$-1$ is negative at each positive embedding and every listed
$K$-unit is negative at the conjugate embedding.

\medskip
\noindent\emph{Finite local witnesses.}
At $p\in\Sigma$ the local image has dimension
$m_p-1+2\mathbf1_{p=2}$, where $m_p$ is the number of irreducible
factors of $F$ over $\QQ_p$. Indeed $m_p=3$ plus the number
of the two fields split at $p$, and the extra dimension at two
is the dimension of the Jacobian. To see the latter correction,
take a sufficiently small open subgroup of $J'(\QQ_p)$ isomorphic
to $\ZZ_p^2$ by the local logarithm. For multiplication by two,
the ratio of cokernel size to kernel size multiplies in a short
exact sequence by the kernel--cokernel sequence. This ratio is
one on the finite quotient and $2^{2\mathbf1_{p=2}}$ on the
open subgroup. The kernel has size $2^{m_p-1}$ by odd-degree
descent. The following witnesses give
that many independent classes in each case. The last column
is the rank of the conditions on the sixteen global columns
including the two real equations.
\begin{center}
\small
\begin{tabular}{rllrr}
\toprule
$p$ & $X$ of witnesses & Binary codes in decimal & Dimension & Rank\\
\midrule
2 & $4,16,6\sqrt3,6+2\sqrt{10}$ & $38,200,115,53$ &4&6\\
3 & $-3,243,-351$ & $192,83,211$ &3&9\\
5 & $5,-7,-40,-92$ & $104,188,232,148$ &4&12\\
23 & $-1,5,-7$ & $34,40,42$ &3&13\\
\bottomrule
\end{tabular}
\end{center}
For every rational entry $F(X)$ is a nonzero local square,
verified by its valuation parity and residue unit (modulo eight
at two). The two quadratic entries in the first row mean the
degree-two divisors obtained by taking local conjugates.
To check existence, one has
\begin{align*}
 F(6\sqrt3)&=-16236288-8957952\sqrt3,\\
 F(6+2\sqrt{10})&=-19725312-6393856\sqrt{10}.
\end{align*}
After division by $2^8$ and $2^{10}$ respectively the differences
from one have valuation strictly greater than two, with
$v_2(2)=1$. Hensel's lemma gives square roots in the respective
quadratic extensions. For $X=a+b\sqrt D$ the retained values
are $(a-\theta)^2-Db^2$ and $(a-\psi)^2-Db^2$.

\medskip
\noindent\emph{Binary verification.}
The following conventions specify the complete finite calculation
in \file{both_rank.py}. At odd primes use valuation parity followed by
the nonsquare bit of the residue unit, using the displayed square
root as uniformiser in a ramified quadratic field. At a split prime
concatenate the two codes, first the root given by the least
nonnegative square root modulo $p^{32}$, then its opposite.
The precision suffices since every encountered valuation is below
$29$. At $2$ use the square root of the radicand as uniformiser
in either ramified field. In addition to valuation parity, use
three bits for units modulo unit squares. They may be computed
modulo eight since a quotient congruent to one modulo eight
is a square by Hensel's lemma, as $3>2v_2(2)$. In each ramified
field $\pi=\sqrt D$ has Eisenstein polynomial and the integers
are $\ZZ_2[\pi]$, with $a+b\pi$ a unit precisely for $a$ odd. Explicitly, for radicand $D$,
enumerate $a+b\sqrt D$ with $0\le a,b<8$, $a$ odd, in
lexicographic order. Assign zero to all unit squares, then make
each first unassigned unit the next basis vector, assigning its
products with the previously encoded units by binary addition.
Start the $K$ code at bit zero and the $L$ code at bit four,
padding with zeroes if necessary.

The matrix of the sixteen global columns in the direct sum of
the four finite ambient spaces has binary rank sixteen. At each
place the table's vectors have rank equal to the local dimension
and hence span the local image. To impose membership, reduce
each global column by this local span and require each row of
the resulting matrix to annihilate the global coefficient vector.
Including the real conditions, a basis of the resulting equations
in hexadecimal, first column at bit zero, is
\[
\begin{array}{rrrrrrr}
 \mathtt{8}&\mathtt{10f7}&\mathtt{cf87}&\mathtt{4571}&
 \mathtt{55}&\mathtt{2932}&\mathtt{ea4}\\
 \mathtt{31}&\mathtt{514}&\mathtt{4}&\mathtt{83}&
 \mathtt{112}&\mathtt{11}&
\end{array}
\]
For example direct enumeration of the $2^{16}$ masks leaves
$\mathtt{0},\mathtt{582},\mathtt{2a00},\mathtt{2f82},
\mathtt{d391},\mathtt{d613},\mathtt{f991},\mathtt{fc13}$.
This proves that $\dim_{\FF_2} J'(\QQ)/2J'(\QQ)\le3$.
Subtracting the dimension two of rational two-torsion gives
the claimed rank bound, transported by the isogeny above.
\end{proof}

\section{The logarithm on the original curve}\label{both:disk}

Return to $\mathcal C$, with equation
\begin{equation}\label{both:original}
 y^2=f(t)=-3(t^2-3)(t^2+5)(t^2-3t+6).
\end{equation}
Write $J=\operatorname{Jac}(\mathcal C)$, $P=(1,12)$, $P^-=(1,-12)$
and $D=[P-P^-]$. The discriminant of $f$ is
$2^{20}3^{18}5^2 23^2$, so $\mathcal C$ and $J$ have good reduction at $11$.

\begin{theorem}[The disk above $t=1$]\label{both:diskthm}
If $\rk J(\QQ)\le1$, then the rational points of \eqref{both:original}
with $t\in1+11\ZZ_{11}$ are precisely $P$ and $P^-$. In fact the
class $D$ has infinite order independently of the rank bound.
\end{theorem}

\begin{proof}
We recall the local integration argument behind the rank-one
Chabauty test, cf.\ \cite[\S\S3.4--3.5]{Siksek}. On the kernel of
good reduction, invariant differentials of the integral Jacobian
have power series with integral coefficients in formal parameters.
An invariant form is closed because the group is commutative.
Its primitive vanishing at the origin is obtained by integrating
along the radial segment formally, with denominator $n$ in
degree $n$. The series converges on parameters divisible by $11$
because $n-v_{11}(n)\to\infty$, also over an unramified quadratic
extension. Invariance under addition shows that the primitive on
a sum equals the sum of the primitives, by differentiation and
evaluation at the origin. These values define $\log_J$ in the
dual space of invariant differentials. Pairing with the logarithm
of a difference of two points in a residue disk therefore amounts
to integrating the pulled-back form there, by uniqueness of the
primitive with fixed constant term.

We compute the tangent of $D$ on this curve, without transporting
differentials across an isogeny. Here $s$ denotes a new local root. Take $s\in\ZZ_{11}$ with $s^2=3$
and $s\equiv27\pmod{121}$. Put
$\kappa=f'(s)=-144s(3-s)\equiv21\pmod{121}$.
The change of variables over $\QQ_{11}$
\[
 X=\frac{\kappa}{t-s},\qquad Y=\frac{\kappa^2y}{(t-s)^3}
\]
sends the Weierstrass point $O=(s,0)$ to infinity. It gives
$Y^2=F_{11}(X)=X^6 f(s+\kappa/X)/\kappa^2$, a monic polynomial of degree five,
with
\[
 F_{11}(X)\equiv X^5+55X^4+80X^3+88X^2+92X+19\pmod {121}.
\]
In these coordinates $P=(X_0,Y_0)\equiv(69,83)\pmod {121}$.
Write $D_1=[P-O]$ over $\QQ_{11}$. Although $O$ is only needed
locally, the class $2D_1=D$ is rational, since $P+P^-\sim2O$.

\smallskip\noindent\emph{A computation modulo $11^2$.}
Translate the additions by a divisor represented by
\[
 U=X^2+bX+c,\qquad V=dX+e,\qquad
 (b,c,d,e)\equiv(0,4,27,14)\pmod {121}.
\]
This means the points above the roots of $U$ with $Y=V$, minus $2O$.
Here $U\mid F_{11}-V^2$ modulo $121$. The two roots are distinct and
conjugate over $\FF_{11}$, and $V$ is nonzero there. We may therefore
fix $U=X^2+4$ and lift the two values of $V$ by Hensel's lemma. The
lifted divisor is defined over $\QQ_{11}$, by conjugacy.

For each addition of $D_1$, form
$W=V+kU=kX^2+lX+j$ with
$k=(Y_0-V(X_0))/U(X_0)$. Modulo $121$ the update is
\[
 \begin{split}
 b_*&=55-k^2-b+X_0,\qquad
 c_*=80-2kl-(b-X_0)b_*-c+bX_0,\\
 (b,c,d,e)&\longleftarrow (b_*,c_*,kb_*-l,kc_*-j).
 \end{split}
\]
Indeed $F_{11}-W^2=(X-X_0)U(X^2+b_*X+c_*)$ by polynomial division,
and the new linear polynomial is the remainder of $-W$ modulo
the last factor. The divisor of $Y-W$ gives the addition law.
The successive values of $U(X_0)$ modulo $11$ are
\[
 2,2,8,9,7,8,6,9,10,9,4,9,10,9,6,8,7,9,8.
\]
All are units. After the nineteen steps the tuple is
$(110,70,82,47)$ modulo $121$, equal to the initial tuple modulo
$11$. Thus $19D_1$ is in the kernel of reduction.

\smallskip\noindent\emph{The logarithm on the original model.}
Let $\xi^2+4=0$ in $\FF_{11^2}$. Matching the final divisor to the
initial one by reduction, the change in the root lifting $\xi$ is
$11\Delta X$ modulo $121$, with
\[
 \Delta X=-\frac{10\xi+6}{2\xi}.
\]
This follows by linearising the two quadratic equations. The
Abel--Jacobi sum map pulls back an invariant differential to the sum
of its copies on the curve. Therefore the value of
$11^{-1}\log_J(19D_1)$ on $g(X)dX/Y$ reduces to
\[
 \Tr_{\FF_{11^2}/\FF_{11}}
       \left(\frac{g(\xi)\Delta X}{27\xi+14}\right).
\]
Indeed each point moves within its own residue disk, where $X$ is
a local coordinate. In the integrated Taylor series only the first
term survives modulo $121$, since $n-v_{11}(n)\ge2$ for $n\ge2$.
For $g=1,X$ the two elements inside the trace are $3\xi,-1$,
of traces $0,9$. Now
\[
 \frac{dX}{Y}=-\frac{t-s}{\kappa}\frac{dt}{y},\qquad
 X\frac{dX}{Y}=-\frac{dt}{y}.
\]
Multiplying by two to pass from $D_1$ to $D$ gives first
coordinate $-2\cdot9\equiv4$ and second coordinate
$4s\equiv9$ modulo $11$. Consequently in the coordinates dual to $dt/y,t\,dt/y$ we obtain
\begin{equation}\label{both:log}
      (\alpha,\beta)=11^{-1}\log_J(19D)\equiv (4,9)\pmod {11}.
\end{equation}
The exact finite calculation, including the polynomial identities
at every addition, is reproduced by \file{both_tangent.py}.

\smallskip\noindent\emph{Uniqueness.}
The nonzero logarithm proves that $D$ is non-torsion. Under the
rank hypothesis the logarithms of $J(\QQ)$ span the line through
$(\alpha,\beta)$ over $\QQ_{11}$. Here the logarithm extends from the
kernel of reduction by taking a multiple there and dividing in
the Lie algebra. Thus the differential
$\omega=(\alpha t-\beta)\,dt/y$ annihilates all these logarithms.
Its numerator at $P$ is $4-9\equiv6\pmod{11}$, a unit.
After changing the sign of $y$ if necessary, any point $Q$
as in the theorem reduces to $P$, because $12$ is a unit at $11$.
The pairing of $\log_J[Q-P]$ with $\omega$ is the integral from $P$
to $Q$ in the residue disk. In $z=t(Q)-1$ its linear coefficient
is a unit, whereas the term of degree $n\ge2$ has valuation at
least $n v_{11}(z)-v_{11}(n)>v_{11}(z)$ if $z\ne0$.
Here the expansion of the differential has integral coefficients
because $y(P)$ is a unit. Hence vanishing forces $z=0$.
This proves the theorem.
\end{proof}

\begin{proof}[Proof of \cref{A}]
By \cref{both:rank} the rank is at most one, and the nonzero
logarithm in \cref{both:diskthm} gives equality. There are no rational
points at infinity. By \cref{diskforced}, any affine rational point
lies over $t\in1+11\ZZ_{11}$. Now \cref{both:diskthm} gives exactly
the two displayed points. Direct substitution verifies both.
\end{proof}

\section{The orientation character on the pencil}

We first give a finiteness argument that also applies to other
pencils. For a number field $F$, brackets now denote classes in
$F^\times/F^{\times2}$.
\begin{lemma}\label{line:criterion}
Let $F$ be a number field and $h,h_1,\ldots,h_r$ nonzero rational
functions over $F$. For every subset $J$ suppose the divisor of
$h\prod_{j\in J}h_j$ has at least six points of odd multiplicity
on $\mathbf P^1_{\bar F}$. Away from zeros and poles only finitely
many $t\in F$ have $[h(t)]$ in the group generated by the $[h_i(t)]$.
\end{lemma}
\begin{proof}
For each $J$, adjoin the square root of the indicated product to
$F(t)$. The cover is geometrically connected since it has a branch
point. Its smooth projective model has genus $(b-2)/2$ by
Riemann--Hurwitz, where $b$ counts the odd points including infinity
when appropriate. Apply Faltings' theorem \cite{kten:Faltings} to
each of these finitely many curves. Any parameter in the assertion
lifts to a rational point of one of them.
\end{proof}

In the notation of \cref{B} take $F=\QQ$, $h=300(t^2-3)(t^2+5)
(t^2-3t+6)(t-2)(t-7)$ and use the six generators of $H_t$ for
the $h_i$. The three distinct irreducible quadratics alone
supply six simple zeros unaffected by multiplication by any
of those generators. Thus the exceptional set is finite even
before imposing \eqref{cong}, away from zeros and poles.
We now determine it exactly under \eqref{cong}. Return to
rational square classes.

We reduce the character test to the rational points just
determined. Only the first three classes will be needed for the
final step.
\begin{proposition}[The two square-class systems]\label{four}
Under \eqref{cong}, $\delta\in H_t$ if and only if at least one
row of the following table holds.
\begin{equation}\label{rows}
\begin{array}{c|rrrr}
 r &[A]&[B]&[C]&[D_r]\\ \hline
  2&-2&6&1&6\\
 -2&-2&6&1&-2
\end{array}
\end{equation}
\end{proposition}

Since $[300]=[3]$ and $[D_2 L_t]=[D_{-2}]$, membership is equivalent
to the squarefree part of $ABCD_r$ being supported on $2,3,5,7$
for some $r$. The absolute pairwise resultants in the coordinate
$t$ are as follows. They can be evaluated by taking the product of
the second polynomial at the roots of the first.
\[
\begin{array}{c|rrrrrr}
 r&AB&AC&AD_r&BC&BD_r&CD_r\\ \hline
  2&64&54&46&46&486&136\\
 -2&64&54&46&46&486&544
\end{array}
\]
A prime dividing a form cannot divide $v$. Thus an odd valuation
outside the four allowed primes requires a second form vanishing at
the same residue, and the prime divides the corresponding resultant.
The primes 5 and 7 cannot divide $A$ since 3 is a nonsquare at both.
Also 7 cannot divide $C$ since $-15$ is a nonsquare there.

\begin{proof}[Proof of \cref{four}]
The only possibilities for $[A]$ are signed products of $2,3,23$.
At 11 and 13 its local class equals that of $-2$. Both 3 and 23
are squares at these two primes, 2 is a nonsquare at both and $-1$
is a nonsquare only at 11. This gives
\[
                 [A]\in\{-2,-6,-46,-138\}.
\]
In particular $|t|<\sqrt3$. For an integer the congruences now
force $t=1$. This conclusion uses no finite search.

For the precise rational assertion the signs of all four forms now
agree with their signs at $(1,1)$. The supports for their respective
classes are contained in
\[
 \{2,3,23\},\quad\{2,3,5,7,23\},\quad
 \{2,3,5,17,23\},\quad\{2,3,5,7,17,23\}.
\]
For each form $f_i$ list the signed squarefree products $c_i$ on
its support with this sign and with $c_i f_i(1,1)$ a square modulo
both 11 and 13. Retain tuples in which each of 17 and 23 divides
an even number of entries. Filter at 32 and 9 successively. For a
modulus $m=p^b$ require that for at least one pair in
\[
      (j,1),\ 0\le j<m,\qquad (1,pj),\ 0\le j<m/p,
\]
all four values $c_i f_i$ are in $\{z^2\bmod m:0\le z<m\}$,
including zero. These charts cover primitive pairs up to scaling by
a unit, which multiplies each form by a square. For either $r$ the
numbers of tuples at these three steps are
\[
                         1024,\qquad 16,\qquad 1.
\]
The last tuple is the corresponding row in \eqref{rows}. This
finite calculation is reproduced by \file{local.py}, with one
implementation using lists of squares and one using valuations.
Conversely either indicated product has the required support.

\end{proof}

\begin{proof}[Proof of \cref{B}]
In both rows of \eqref{rows}, the first three entries give
$[-3ABC]=[36]=[1]$. Division by $v^6$ supplies a rational point
of \eqref{aff}. By \cref{A} one has $t=1$. Conversely both rows
hold at $1$, proving membership by \cref{four}.
\end{proof}

\section{Consequences for the mixed cycle map}
For the rest of the paper $t$ satisfies \eqref{cong}; the variable in the
topological family below will instead be denoted by $z$. The forms $A,B,C,D_r$
are no longer needed. Let $Y$ denote the smooth reciprocal cover with rows
$(a_i,b_i)$ equal, in order, to $(1,2),(1,-9),(1,7/9),(1/7,-1/2)$ and equations
$\prod_{i=1}^4z_i=1$, $y_i^2=(1-a_i z_i)(1-b_i z_i)$ on the torus,
obtained by pulling the four row covers back to the smooth toric
resolution $X$ of the closure of $\prod_i z_i=1$ in $(\PP^1)^4$.
At each two-zero, two-pole node use the staircase subdivision
with the same order of row indices on the zero and pole sides,
as in \cite[Section~4]{SevenVIII}.
Its pole characters are those of the square roots of $a_i b_i$,
as follows by taking $y_i/z_i$ at infinity.
For an odd prime $\ell$ let $C_{i,j,c}$ be the cokernel of the
cycle map from codimension-$c$ cycles on $Y^i\times S_t^j$
over $\QQ$, with $\Zl$ coefficients, to the Galois invariants
of geometric $H^{2c}_{\et}$ with twist $c$. Put
$E_t=\QQ(\sqrt{\delta})$, using any representative. In the anti-invariant lattice
$T=H^2_{\et}((S_t)_{\Qbar},\Zl(1))^-$ of rank seven let $\Omega$
be the unnormalised alternating tensor of a basis, obtained by
summing over the seven-factor permutations with their signs.
Here the minus sign denotes the $-1$ eigenspace of the covering
involution $\jmath$ of $S_t$. We write $\CH^c$ for codimension-$c$
cycles modulo rational equivalence and $\mathrm{cl}$ for the
geometric cycle class map. At this fixed $\ell$ define
\[
 \mathfrak v_t=\{a\in\Zl:a\Omega\in
 \mathrm{cl}(\CH^7((S_t)_{E_t}^7)\otimes\Zl)\}.
\]
A basis change multiplies $\Omega$ by a unit, so this is intrinsic.
Any further finite extension of degree a power of two leaves the ideal
unchanged. Restriction gives one inclusion and transfer,
divided by the degree, gives the reverse since $\Omega$ is invariant
over $E_t$.

\subsection{The two specialisations of the surface}
The quadratic factor has four pairs of transverse intersections with the
grid lines, of discriminants $-4L_t,5L_t,-3L_t,5L_t$. Together with
the four grid crossings and the ordinary node at $(\infty,\infty)$
they give thirteen disjoint nodes. Indeed the tangent cone at infinity
is $u_0^2-tu_0v_0+v_0^2$ in reciprocal coordinates $u_0,v_0$,
and an affine singularity of the conic component would force $x=y=0$ and $t^2=4$.
All nonvanishing conditions hold at both primes of \eqref{cong}
by setting $t=1$ there. Blow up the thirteen points downstairs.
The smooth strict branch has class $-2K$ for the canonical class
$K$ of this blow-up. Indeed the branch has bidegree $(4,4)$
and the strict transform loses twice each exceptional divisor,
whereas the canonical class gains each divisor once. The double cover has trivial canonical class,
and the two summands $\mathcal O$ and $\mathcal O(K)$ in the direct
image of its structure sheaf give irregularity zero. It is a K3 surface.

At odd $\ell$ write $\pi$ for the resolved double cover.
On geometric \'etale cohomology $\pi_*\pi^*=2$ and
$\pi^*\pi_*=1+\jmath^*$, since the cycle of the fibre product
is the sum of the two graphs. Thus the invariant lattice in degree
two is the pullback of the two rulings and thirteen exceptional
classes. Its pairing is twice a unimodular one. Taking sums and
differences for the four pairs gives eleven fixed basis directions
and four lines of the indicated characters (a character may be
trivial). The duals are algebraic and the orthogonal complement
$T$ is unimodular. The end classes too have algebraic duals, since
the pullback of a point has degree two.

We show that there are no further geometric divisor classes.
Let $G_p$ be geometric Frobenius on the twisted anti-invariant
space at $p=11,13$, using auxiliary coefficients $\QQ_5$.
Write $f_1$ for the right side of the surface equation at $t=1$
and $\eta_q$ for the quadratic character, zero at zero. Then
\[
 s_j=\Tr((pG_p)^j)=-2+\sum_{x,y\in\FF_{p^j}}\eta_{p^j}(f_1(x,y)).
\]
In fact subtract the point count of the blown-up base from that
of the double cover. Only the untwisted anti-invariant middle
cohomology contributes. Each line at infinity away from the common
node contributes $-1$, by the character sum of a split monic
quadratic with simple roots. The exceptional line at a rational
node and its smooth genus-zero double cover both have $p^j+1$
points, and a nonrational node contributes nothing. Direct summation
for $j=1,2,3$ gives respectively
$(-9,-205,3495)$ and $(3,35,-3405)$. The determinant signs
$\delta_p$ follow from $\delta$ in \cref{B} and are $+1,-1$.
Since $G_p$ is orthogonal in odd dimension, remove the root
$\delta_p$ and use reciprocity. More explicitly take $c_0=1$ and
$jc_j=-\sum_{h=1}^j c_{j-h}(s_h-(p\delta_p)^h)$.
The remaining monic sextic has initial coefficients $c_j/p^j$
for $j=0,\ldots,3$. Thus $\det(X-G_p)=(X-\delta_p)\Phi_p(X)/p$ with
\begin{align*}
\Phi_{11}&=11X^6+20X^5+33X^4+32X^3+33X^2+20X+11,\\
\Phi_{13}&=13X^6-16X^5+15X^4-8X^3+15X^2-16X+13 .
\end{align*}
These are irreducible modulo $q=3,17$, respectively. One direct
test is to iterate $h_0=X$, $h_{j+1}=h_j^q\bmod\Phi_p$;
in both cases $\gcd(\Phi_p,h_j-X)=1$ for $j=1,2,3$, excluding
every possible factor of degree at most three. Neither monic
rational polynomial is integral, so neither has a root of unity.
A nonzero geometric divisor space in $T$ would have finite Galois
image, since finitely many divisor classes spanning it are
all defined over a common number field. It would therefore equal the simple $\delta_p$-line at both
primes. That line is nondegenerate by orthogonality and simplicity.
On its common orthogonal complement $V$ the product of a Gram
matrix with $G_p-G_p^{-1}$ is invertible skew-symmetric. Its
determinant is a square by the Pfaffian. Factoring $G_p-G_p^{-1}$
and using $\det(G_p|_V)=1$ gives the square class of $\det V$
as $\Phi_p(1)\Phi_p(-1)$, since the determinant of the
skew factor is $\Phi_p(1)\Phi_p(-1)/p^2$. Yet the two products $2560,1536$
have opposite valuation parity at five.

Consequently the transcendental rank is seven. By Zarhin's
theorem \cite{Zar83} its Hodge endomorphism field is totally
real or CM of degree dividing seven. A totally real field of
degree seven would put the two conjugate Hodge lines of types
$(2,0),(0,2)$ in the same one-dimensional complex eigenspace,
which is impossible. Thus the field is $\QQ$ and the Hodge
group is $\SO_7$. The K3 Mumford--Tate theorem
\cite{Tan90,Tan95,And96} identifies the connected group on
$T\otimes\Ql$ with $\SO(T\otimes\Ql)$ at every prime $\ell$.
Its inverse pairing is realised by the projected diagonal.

\subsection{The topology and the boundary of the threefold}
Here $K=\QQ(\sqrt{2},\sqrt{-1},\sqrt{7})$ is the pole field.
Set $f_i(z_i)=(1-a_i z_i)(1-b_i z_i)$.
The slopes in each row are distinct and nonzero, and none of
the sixteen products of one slope from each row equals one.
Let $C_i$ be the smooth completion of $y_i^2=f_i(z_i)$, a projective line, and
$C_i^\circ$ its complement of the four points over zero and infinity.
\emph{The open fibre.} Put $B=\prod_i C_i^\circ$, $f=\prod_i z_i:B\to\CC^\times$
and $Y^\circ=f^{-1}(1)$. In degrees $j\le2$ the inclusion of $Y^\circ$ in the
pullback $\widetilde B$ of the universal cover of $\CC^\times$ induces an
isomorphism on integral homology. We justify this for the nonproper map $f$.

Compactify the graph over $z\in\CC^\times$ by resolving $\prod z_i=z$ torically
(scale one coordinate by $z$), then pulling back the four double covers. This is
proper over the base. At the boundary the vanishing and polar coordinates are
unbranched. The remaining finite nonzero coordinates are independent torus
coordinates on the stratum, possibly with an extra torus coordinate over a
two-zero, two-pole point. Indeed their characters form a primitive direct summand
in the character lattice of the orbit, as one can omit a boundary index in the
relation $\prod z_i=z$. In a smooth fan chart the boundary equations are coordinate
hyperplanes. The free coordinates are units with independent differentials along
the orbit, and together with $z$ can be included among the local coordinates.
At each branch replace the corresponding free local parameter by its square root.
Thus the boundary is relatively normal crossing. In the interior the only critical
points occur when all four rows ramify. There are sixteen, all nondegenerate since
$\log f$ is a sum of one-variable functions with simple critical points. None lies
over $1$.

On the universal cover write $z=\exp w$ and exhaust by closed discs centred at
zero with regular radii. On each compactified inverse image $|w|^2$ has, away from
its minimum fibre, only the interior critical points described above. The real
quadratic term there is the real part of a nondegenerate complex quadratic form,
of real index four. Near the boundary lift the radial field in the relative
coordinates above, tangent to every boundary face. Patch the lifts by a partition
of unity with a gradient-like field in the interior. The Morse deformations
preserve the complement, since the flows exist on compact strips and preserve
each face in both directions. A small disc retracts to the minimum fibre by
the same lifting argument. At a critical radius one attaches disjoint real
four-handles in the interior, even for coincident critical values. Passing to
the union proves the assertion. Compare \cite[Section~5]{DPScover}.

Each punctured line retracts to a bouquet of three circles. Choose a free basis
mapping by $z_i$ to $1,0,0$ in $\ZZ$, multiplying the other generators by powers
of a meridian over zero. Over $A=\ZZ[z,z^{-1}]$ the cellular complex of
$\widetilde B$ is the tensor product of four two-term complexes $A^3\to A$ with
row $(z-1,0,0)$. Selecting a zero edge in each of $k$ rows gives a shifted Koszul
complex on $4-k$ copies of $z-1$. Subtracting the first generator from the others
leaves one nonzero differential. For $j\le2$ the homology over all choices is free
over $\ZZ$ of rank
$\sum_{k=0}^j \binom4k 2^k \binom{3-k}{j-k}$.
It injects into $H_j(B,\ZZ)$ by $z=1$, since the surviving wedges specialise to part
of an integral basis. The ranks in degrees one and two are $11$ and $43$.

\emph{Filling the boundary.}
Write $V_i=\ZZ^4/\langle(1,1,1,1)\rangle$ with meridians $e_{ia}$ labelled
$a=0,1$ over zero and $a=2,3$ over infinity. Put $V=\bigoplus V_i$.
The image of $H_1(Y^\circ,\ZZ)$ is the kernel in $V$ of the map taking the
first two meridians in each row to $1$ and the other two to $-1$, by the
description of the cyclic cover. The group $H_2(Y^\circ,\ZZ)$ embeds in
$\bigoplus_{i<j}V_i\otimes V_j$. The rays of the small resolution give $48$
boundary components indexed by edges $e=((i,a),(j,b))$ with $i\ne j$,
$a<2\le b$. Each open stratum has the other two rows free, so it is connected.
Its meridian maps to $m_e=e_{ia}+e_{jb}$ since both local orders are one.
Two edges with one shared labelled endpoint and three distinct row indices meet
along a curve. The local linking torus maps to the projection of $m_e\wedge m_{e'}$
onto the distinct-row summands by the cross product on the product of bouquets.
It bounds in $Y$ by filling one meridian disc.

Here are the finite integer calculations used below. A unit entry means an invariant
factor equal to one. The complete matrices are generated by \file{boundary.py}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rows of the matrix & size & rank & unit entries\\
\midrule
$m_e$ & $48\times12$ & 11 & 11\\
Projected wedges for the indicated pairs & $192\times54$ & 43 & 43\\
Signed squares on four distinct rows & $96\times48$ & 33 & 33\\
\bottomrule
\end{tabular}
\end{center}
Explicitly replace $e_{i3}$ by $-e_{i0}-e_{i1}-e_{i2}$. In the second matrix
use all two by two minors of the two rows with columns in distinct blocks. In the
last use the alternating coefficients $1,-1,-1,1$ on a rectangle of two zeros
and two poles on four different rows with either label at every vertex.
Integral Smith reduction gives the displayed numbers. The first two spans
are primitive of full required rank in their ambient free groups, hence
generate the two open homology groups.

By excision and Thom isomorphism, $H_j(Y,Y^\circ;\ZZ)=0$ for $j<2$ and
$H_2(Y,Y^\circ;\ZZ)=\ZZ^{48}$. Intersections of boundary components have real
codimension at least four, so chains through dimension three can avoid them
by transversality. The boundary map sends a normal disc to its meridian.
The linking tori kill the image of $H_2(Y^\circ,\ZZ)$. Thus
\[
 H_1(Y,\ZZ)=0,\qquad H_2(Y,\ZZ)=\ker(\ZZ^{48}\longrightarrow V),\quad e\mapsto m_e .
\]
The coordinates of a curve in the last description are intersections with the
boundary divisors. Duality and the universal coefficient theorem give torsion
freeness in all degrees.

\emph{Ranks and the involution.}
The open Euler characteristic is $-64$. Expand the product of the four counts
$2-\mathbf1_{\rm branch}$ on the torus by Euler integration. Fewer than three
fixed branch coordinates leave a positive-dimensional torus, exactly three give
$-4\cdot2^3\cdot2$, and four do not occur. For unordered types of the numbers
of zero and polar coordinates $(1,1),(2,1),(3,1),(2,2)$ the boundary contributions,
including both orders, are $192,-384,128,192$ respectively. Each fixed position
has two labels, each free punctured line has Euler characteristic $-2$, and each
two-by-two node is replaced by a line. Thus $\chi(Y)=64$ and $b_3=12$.
The boundary divisors, defined over $K$, span integral $H^2$ by the dual
meridian presentation. We verify the corresponding assertion for curves.
For a vector in the kernel of the meridian map the sums of its edge coefficients
at the four vertices in row $i$ all equal an integer $c_i$, by the defining
relation of $V_i$. For a curve this is its degree under projection to $C_i$,
since the pullback of a puncture is the sum of the incident divisors with
multiplicity one. To realise the $i$-th coordinate vector fix a zero and a pole
in two other rows and a nonpunctured $K$-point in the fourth. Vary the $i$-th
point freely. There is no two-by-two node on this curve. Each $C_j$ is rational
over $K$ since it has a point over zero.

The subgroup with all $c_i=0$ has rank $37-4=33$. Above a two-by-two node
the exceptional line has intersection vector the corresponding signed square
up to overall sign. Indeed the local equation is $xy=uv$ after multiplying a
coordinate by a unit. In the small resolution the four toric rays satisfy the
rectangle relation with coefficients $1,-1,-1,1$. The two divisors off the
chosen diagonal each meet the line transversely at one end, and the other two
degrees follow from the principal coordinate divisors. The row covers are
unramified at the node. All $96$ lines are defined over $K$ and the third
Smith calculation proves that their span is primitive of rank $33$. They
therefore generate this subgroup integrally.

Over $\Zl$ change each pair of pole labels into its sum and
difference. In the edge group for pole row $j$ its difference
occurs six times, from the two zero labels in each other row.
The meridian map takes each difference to the same nonzero
difference in $V_j$. Its kernel in these six copies has rank
five. The four characters are distinct and all remaining
directions are trivial. Duality gives the same multiplicities
in degrees two and four after Tate twist. The integral duals
are algebraic by the preceding calculation. A point on a split
exceptional line supplies a degree-one class over $K$.

\subsection{The two middle summands}
Let $\Gamma_0$ consist of the independent changes of signs of the
$y_i$, let $\chi$ be their product and let $e_\chi$ be the average
of their graphs weighted by $\chi$. Put $A_i=a_i b_i$.
We use the involution and elliptic identification of
\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $\iota$ of $Y$ with $\iota^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Gamma_0$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $\iota\circ\sigma$ with $\sigma\in\Gamma_0$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm \iota^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.

For the specialisation of \cite[Theorem~6.1]{SevenX},
$\prod_i(a_i-b_i)=-10/7$. After scaling the four branch
parameters by $\gamma_1\gamma_2$ one obtains
\[
 \begin{aligned}
 (e_1,e_2)&=(a_1a_2+b_1b_2,\ a_1b_2+b_1a_2)=(-17,-7),\\
 (e_3,e_4)&=A_1A_2(a_3a_4+b_3b_4,\ a_3b_4+b_3a_4)=(31/7,7).
 \end{aligned}
\]
Their cross-ratio
$(e_1-e_3)(e_2-e_4)/((e_1-e_2)(e_3-e_4))$ is $35/3$. The ranks exhaust $b_3$. Since the projectors are self-adjoint
for cup product and integral at odd primes, the corresponding
lattices are unimodular alternating. Their inverse pairings are
algebraic over $K$ by applying these projectors to the diagonal.
Indeed $e_\chi$ vanishes on degree two because each boundary
divisor involves only two row labels, so a sign change in an
unused row fixes it. Duality gives the same conclusion in degree
four, degrees zero and six are trivial representations, and
degrees one and five vanish. Thus only the middle component
survives, with the sign fixed by the cup-product convention.
The elliptic curve has good ordinary reductions at $11,13$
with traces $4,2$ by counting the displayed cubic. Here is a
direct check that there is no complex multiplication. By
\cite[Theorem~III.7.4]{Sil}, a quadratic endomorphism field
tensored with $\QQ_2$ would act faithfully on the rational
$2$-adic Tate module. Every geometric endomorphism is defined
over a finite extension, so the action would commute with some
positive power of arithmetic Frobenius at each of $11,13$.
For $p=11,13$ its characteristic polynomial before taking
powers is $X^2-a_pX+p$ with the stated trace $a_p$. The two
roots have distinct $p$-adic valuations since $p\nmid a_p$.
Their positive powers remain distinct, so the centraliser of
every such power is the same two-dimensional algebra as that
of Frobenius. The alleged quadratic algebra would equal both
centralisers. At $11$ the discriminant is $-28$, a square in
$\QQ_2$, and at $13$ it is $-48$, a nonsquare. One algebra is
split and the other a field, a contradiction. Thus the connected
derived group on $U_\ell$ is $\SL_2$ by \cite{SerreOpen}.
\section{Integral invariants of orthogonal lattices}\label{sec:invariants}

The passage from rational to integral coefficients for the mixed cycle map is a statement of invariant
theory over $\Zl$: the obvious invariant tensors of a unimodular lattice span a \emph{saturated}
submodule of every tensor power. We give an explicit integral basis in every rank. The only
representation theory needed is in characteristic zero.

\subsection{Pairing tensors and determinant tensors}\label{ssec:tensors}
Let $A$ be a free module of rank $n$ over a commutative ring in which $2$ is invertible, with a
unimodular symmetric bilinear form, and let $\gamma_A\in A\otimes A$ be its inverse form tensor $\sum_i a_i\otimes a_i^\vee$ for a basis and its pairing-dual basis.
For a perfect matching $\mu$ of $\{1,\dots,2r\}$, that is, a partition into $r$ pairs, the
\emph{pairing tensor}
\begin{equation}\label{eq:gammamu}
 \gamma_\mu\in A^{\otimes 2r}
\end{equation}
is the tensor obtained by placing a copy of $\gamma_A$ in the two slots of each pair of $\mu$. For a basis
$a_1,\dots,a_n$ of $A$ the \emph{determinant tensor} is
\begin{equation}\label{eq:OmegaA}
 \Omega_A=\sum_{\pi\in\mathfrak S_n}\sgn(\pi)\,a_{\pi(1)}\otimes\dots\otimes a_{\pi(n)}\in A^{\otimes n};
\end{equation}
another basis changes it by the determinant of the base change, a unit, and $g\,\Omega_A=\det(g)\,\Omega_A$
for every automorphism $g$ of $A$. Its coefficients in the basis of pure tensors are $0$ and $\pm1$, so
it is not divisible by any non-unit. For a subset $J\subseteq\{1,\dots,b\}$ of cardinality $n$ and a
perfect matching $\mu$ of the complement we write
\begin{equation}\label{eq:OmegaJ}
 \Omega_J\otimes\gamma_\mu\in A^{\otimes b}
\end{equation}
for the tensor with $\Omega_A$ in the slots of $J$ (in increasing order) and $\gamma_\mu$ in the others.
All these tensors are compatible with base change, the $\gamma_\mu$ are fixed by $\Orth(A)$, and the
$\Omega_J\otimes\gamma_\mu$ are fixed by $\SO(A)$.

\subsection{A characteristic-zero bound}\label{ssec:FFT}
For $\epsilon=0,1$ let $\Lambda_\epsilon(b,n)$ consist of the partitions $\lambda$ of $b$ with at most
$n$ rows, padded with zeros to length $n$, such that $\lambda_i\equiv\epsilon\pmod 2$ for every $i$.
Write $f^\lambda$ for the number of standard tableaux of shape $\lambda$.

\begin{lemma}[Orthogonal character bound]\label{lem:FFT}
Let $V$ be a non-degenerate quadratic space of dimension $n\ge1$ over an algebraically closed field of
characteristic zero. The $\det^\epsilon$-space of $\Orth(V)$ on $V^{\otimes b}$ has dimension at most
$\sum_{\lambda\in\Lambda_\epsilon(b,n)}f^\lambda$. The two character spaces together give all
$\SO(V)$-invariants.
\end{lemma}

\begin{proof}
Use the Schur--Weyl decomposition
\[
 V^{\otimes b}=\bigoplus_{\lambda\vdash b,\ \ell(\lambda)\le n}[\lambda]\otimes S_\lambda V ,
 \qquad \dim[\lambda]=f^\lambda
\]
where $\ell(\lambda)$ denotes length and $S_\lambda V$ is the irreducible polynomial module of highest
weight $\lambda$ (see \cite[\S4.19]{EGH}). Fix an orthonormal basis. For the upper triangular Borel $B$,
the set $B\Orth(V)$ is dense in $\GL(V)$: the differential of multiplication at the identity is
surjective since every matrix is a sum of an upper triangular and a skew-symmetric matrix.
Choose a highest weight vector $\varphi$ in $(S_\lambda V)^*$, of weight
$(-\lambda_n,\ldots,-\lambda_1)$. For $u$ in the $\det^\epsilon$-space of $S_\lambda V$ the regular
function $g\mapsto\varphi(gu)$ on $B\Orth(V)$ is determined by $\varphi(u)$, by the two transformation
laws. If $\varphi(u)=0$, it vanishes everywhere by density, hence $u=0$ by irreducibility. Thus the
dimension is at most one. For non-zero $u$ the two laws must agree on diagonal sign matrices, forcing
$\lambda_i\equiv\epsilon\pmod 2$ for all $i$. Finally the quotient $\Orth(V)/\SO(V)$ has order two.
\end{proof}

\subsection{Integral tableau bases}\label{ssec:saturation}
Let $I_b$ and $I_b^{\det}$ denote the spans of \eqref{eq:gammamu} and \eqref{eq:OmegaJ}, respectively,
with an empty family giving the zero module. The empty matching on zero slots gives the scalar $1$.

\begin{proposition}[Saturation in both characters]\label{prop:saturation}
Let $A$ be a unimodular symmetric lattice of rank $n\ge1$ over $\Zl$ for $\ell$ odd. Put $I_b^0=I_b$
and $I_b^1=I_b^{\det}$. For $\epsilon=0,1$ one has
\begin{equation}\label{eq:sat}
 I_b^\epsilon=A^{\otimes b}\cap
 \big((A\otimes\Ql)^{\otimes b}\big)^{\Orth,\det^\epsilon},
 \qquad \rk I_b^\epsilon=\sum_{\lambda\in\Lambda_\epsilon(b,n)} f^\lambda ,
\end{equation}
where the superscript on the right denotes the indicated character space of the algebraic group.
These two lattices together form a direct summand of $A^{\otimes b}$. For $r\le n$ all $(2r-1)!!$
pairing tensors form a basis of $I_{2r}$, and $I_n^{\det}=\Zl\,\Omega_A$.
\end{proposition}

\begin{proof}
For each standard tableau of each allowed shape take its columns in order, read from top to bottom.
In the odd-row case place $\Omega_A$ in the first column, which has length $n$, and remove this column.
All remaining row lengths are even. Pair consecutive columns, which therefore have equal heights.
For columns $I=(i_1,\ldots,i_h)$ and $J=(j_1,\ldots,j_h)$ take the tensor
\[
 B_{I,J}=\sum_{\pi\in\mathfrak S_h}\sgn(\pi)\,
   \gamma_{\{\{i_s,j_{\pi(s)}\}:1\le s\le h\}}
\]
on those slots. Assemble these factors in their prescribed slots to obtain one tensor per tableau.
It belongs to $I_b^\epsilon$ and transforms by $\det^\epsilon$.

Choose an orthogonal basis with unit norms $d_1,\dots,d_n$. Such a basis exists by splitting off a
vector of unit norm repeatedly: if all norms vanish modulo $\ell$, polarization contradicts
non-degeneracy. Use this basis also for $\Omega_A$. Order coordinates of the tensor power by the
lexicographic order on index words of length $b$. In $B_{I,J}$ a coordinate is the determinant of
the matrix of inverse-form entries with the indicated row and column indices. Thus both columns must
carry distinct indices within each column and the same set of indices as each other. The least possible
word assigns $1,\ldots,h$ in order down each column of height $h$, including the volume column if
present. Indeed at the first difference the smaller indices in that column have already been used.
This coefficient is a unit, each column pair contributing $\prod_{i=1}^h d_i^{-1}$.

The least word gives the row of every entry, so determines the tableau since rows increase. Ordering
the tensors by these words gives a triangular minor with unit diagonal entries, even when the two
characters are taken together. The resulting span is a direct summand. Its dimension over $\Ql$
attains the upper bound of \cref{lem:FFT} after scalar extension. This proves \eqref{eq:sat} and the
same spanning assertion over any characteristic-zero field by the identical construction over its
algebraic closure and descent. For $r\le n$ label the pairs of a fixed matching by distinct basis
indices and use the corresponding coordinate. It is a unit for that matching and zero for all other
matchings, proving independence. The last assertion follows from \eqref{eq:OmegaJ}.
\end{proof}

\subsection{The symplectic calculation}
For each of the two symplectic lattices, the integral invariant
tensors are generated by placements of the inverse pairing. Here is
the integral step. On $2r$ slots take the map from the free
$\Zl$-module on perfect matchings to the tensor lattice that inserts
the inverse pairing. After reduction over an algebraic closure of
$\Fl$, the symplectic first fundamental theorem, in its Brauer
centraliser form \cite[Theorem~1.4]{DDH08}, gives surjectivity onto
the algebraic-group invariants by self-duality. The rank of the
reduced matrix is at least the characteristic-zero invariant
dimension. Indeed the saturated lattice of rational invariants
injects after reduction into these special-fibre invariants,
since the symplectic group scheme is flat and the invariance
equations hold over the fraction field. Conversely the reduced
matrix cannot have larger rank than its generic rank. Thus a
maximal minor is a unit and the pairing products span the full
integral invariant lattice. In odd degree the central element $-1$
rules out invariants.

\section{The mixed obstruction}
We return to the ideals $\mathfrak v_t$ and cokernels $C_{i,j,c}$
at a fixed odd prime $\ell$. By a connected derived group we mean
the derived subgroup of the identity component of the Zariski
closure of the Galois image over $\Ql$.

\begin{corollary}[Mixed powers]\label{geom}
At $t=1$ one has $E_1=\QQ(\sqrt{-6})$ and a split injection
\[
             (\Zl/\mathfrak v_1)^{800}\ \lhook\joinrel\longrightarrow\
             C_{2,8,10}.
\]
If in addition the connected derived group on $W_\ell$ is
$\Sp_{10}$ in its defining representation, this injection is
an isomorphism. Under this additional hypothesis all mixed cycle
maps at $t=1$ are surjective precisely when $\mathfrak v_1=\Zl$,
and all $C_{i,j,c}$ vanish for every $t\ne1$ subject to \eqref{cong}.
\end{corollary}

\begin{proof}
\emph{The direct summand.}
At $t=1$ the four node characters have classes $3,-15,1,-15$
and the orientation has class $-6$. Let $M$ be the compositum
of the pole, node and orientation fields. Its degrees over $\QQ$
and $E_1$ are powers of two. For each pole character choose a
basis of the corresponding rank-five summand in twisted degree
two of $Y$ and the dual basis in twisted degree four, extended
to dual bases on the full lattices. All their elements are
algebraic over $M$ with $\Zl$ coefficients. Write $d$ for the
node difference with character $3$ and $d^\vee=-d/4$ for its
dual, since $d^2=-4$.

In the two ordered $Y$ slots take one basis vector each, using
the character pairs $(2,-1),(7,-14)$ or their reverses. In
one of the eight surface slots put $d$ and in the remaining
seven put $\Omega$ in increasing order. These tensors have degree
$20$ and twist $10$. Each is Galois invariant because its character
is $[(-2)\cdot3\cdot(-6)]=[1]$. There are $4\cdot5^2\cdot8=800$
such insertions.

For each choice, intersect an arbitrary invariant with the two
dual curve classes and $d^\vee$ in the indicated slots, then push
forward along those three factors. In the seven remaining factors
apply the algebraic projector $(1-\jmath^*)/2$ in each slot. It
kills degrees zero and four, so the result belongs to $T^{\otimes7}$
and is fixed over $M$. Restriction to a finite extension preserves
the connected monodromy group. Hence the result is fixed by
$\SO_7$ and belongs to $\Zl\Omega$ by \cref{prop:saturation}:
in odd degree the ordinary orthogonal invariants vanish, and the
determinant eigenspace here has rank one. Extract its coefficient.
The resulting maps to $\Zl$ are dual to the insertions, by the
chosen dual bases and the orthogonality of $T$ to $d$.

On cycle classes every operation in this extraction is algebraic
over $M$. Normalised transfer to $E_1$ therefore places each
coefficient in $\mathfrak v_1$. Conversely any multiple of an
inserted tensor by an element of $\mathfrak v_1$ is algebraic
over $M$ by the definition of the ideal and external products.
Its invariance and normalised transfer to $\QQ$ make it algebraic
over $\QQ$. Thus insertion and extraction descend to the indicated
quotients, with composite the identity. This argument uses no
hypothesis on $W_\ell$.

\emph{Completeness under the symplectic hypothesis.}
Over the splitting field of all the characters, the connected
derived groups on the middle pieces now have Lie algebras
$\mathfrak{sp}_{10},\mathfrak{sl}_2,\mathfrak{so}_7$.
The joint derived algebra projects onto each. After extension to
an algebraic closure these are pairwise nonisomorphic simple Lie
algebras, so the joint algebra is the product. Indeed the kernel
of projection onto the first two is an ideal of the third. If
zero, the third would be a simple quotient of the product of the
first two, which itself is a product by the same two-factor argument.

In a fixed K\"unneth summand the integral invariants for this product
are tensor products of the saturated invariant lattices. To see
this, extend a basis of each saturated lattice to an ambient basis
and intersect the rational product with the integral tensor product.
The orthogonal invariants for the connected group decompose into
the ordinary and determinant characters by the quotient of order
two. By \cref{prop:saturation} and the symplectic calculation, all
terms are generated by algebraic basis classes, pairings and at
most one volume. Each pairing has precisely the Tate twist required
by its degree. In the twisted cohomology the only remaining
characters come from the poles, nodes and the volume, the last
with character $\delta$. One may average generators over the
finite character group, whose order is a unit in $\Zl$. Thus
only terms of trivial total character survive. Terms without
volume descend as cycle classes by normalised transfer. If $t\ne1$,
\cref{B} excludes every term containing a volume.

At $1$ the pole span is generated by $[-1],[2],[7]$ and the node
span by $[3],[-15]$. In a common element the valuation at five
kills the second node exponent and the valuation at three kills
the first. Thus the required decomposition of $[-6]$ as a product
from the two spans is uniquely $[-2][3]$. No single pole contributes
$[-2]$. At least two pole slots and one node slot are needed besides
the seven volume slots. In $Y^2\times S_1^8$ this exhausts all
slots, and degree $20$ forces the three extra slots to have degree
two each. The ordered pairs listed above exhaust the possibilities.
Hence the split injection is surjective. The same transfer argument
works for all powers if $\mathfrak v_1=\Zl$, and the converse follows
from the injection.
\end{proof}

\subsection*{Scope and open questions}
The multiplicity 800 is compatible with a zero cokernel. The
argument does not calculate $\mathfrak v_1$. As a separate
implication, if one uses the rational algebraicity assertion of
\cite[Theorem~D]{XV} for this fibre, then $\mathfrak v_1\ne0$ at
every odd prime and $\mathfrak v_1=\Zl$ outside a finite set.
Indeed one rational cycle over $E_1$ spanning the determinant line
can be cleared of denominators in integral Betti cohomology.
Its class is then an integer multiple $m\ne0$ of a primitive
volume, because the integral anti-invariant kernel is saturated
and the alternating tensor has a coordinate equal to one in a
basis extending its basis. Comparison with \'etale cohomology
places $m$ in the ideal at every odd prime, up to a unit. This
external algebraicity assertion is not used in \cref{geom}.

There is a separate way to supply the symplectic hypothesis.
The ordered rows defining $Y$ are precisely those of
\cite[Corollary~13.1]{Ramification}. The same product-one torus,
four square roots and character projector give the same $W_\ell$.
That corollary, which uses arithmetic tensor curve reciprocity,
gives algebraic monodromy $\GSp_{10}$ for this factor at every
prime. Its connected derived group is $\Sp_{10}$. With that
external input the map in \cref{geom} is therefore an isomorphism
for all odd primes. This implication gives no value for
$\mathfrak v_1$.

Which odd primes, if any, have a proper ideal, and with what
valuation? Can one control the complementary summands without
using the external monodromy result or assuming full symplectic monodromy on $W_\ell$? Can one classify
the exceptional parameters beyond the residue conditions
\eqref{cong}? These questions remain open here.

\section*{Code and reproducibility}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883711}{10.5281/zenodo.25883711}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
Use Python 3.11 or later with assertions enabled. The primitive
residue charts and the reductions of the elliptic point are checked
in \file{global_check.py}. The elliptic descent is the first part of
\file{mw.py}. The Richelot calculation and local ranks are in
\file{both_rank.py}, and the translated Jacobian computation is in
\file{both_tangent.py}. Both use SymPy. The three Smith calculations use \file{boundary.py}.
For the two K3 reductions use \file{volume_count.cpp} in the
specialisation dataset with extension degrees one to three. The two implementations of
the four-form residue tests are in \file{local.py}. These finite
calculations use exact integers, polynomial identities and finite
rings. Neither a height conjecture nor a rank estimated from
an analytic $L$-function is used.

\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with the mathematical development,
the verifiers, drafting and review. The proofs are presented for
independent mathematical verification.

\end{document}